\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=1.04in,bottom=1.04in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\definecolor{accent}{HTML}{125C76}
\definecolor{ink}{HTML}{172D3C}
\definecolor{slate}{HTML}{526875}
\definecolor{rulegray}{HTML}{C2D1D8}
\usepackage[pdfencoding=auto,psdextra,colorlinks,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={A quadratic bound for the exact subrank of matrix multiplication},
pdfauthor={AI-generated research for George Vengrovski},pdfsubject={Tensor subrank and exact restrictions}}
\makeatletter
\def\ps@paper{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\color{ink}\bfseries
Exact subrank of matrix multiplication\hfil\mdseries\color{accent}\nouppermark}\vskip5pt{\color{rulegray}\hrule height .45pt}}}
\def\@oddfoot{\vbox{{\color{rulegray}\hrule height .45pt}\vskip7pt\hbox to\textwidth{\sffamily\footnotesize\color{slate}George Vengrovski\quad\textperiodcentered\quad December 2026\hfil\color{ink}\bfseries\thepage}}}
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\def\ps@firstpage{\ps@paper\def\@oddhead{}}
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.65ex plus -.4ex minus -.2ex}{1.22ex plus .3ex}{\large\sffamily\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -.3ex minus -.2ex}{.88ex plus .2ex}{\normalsize\sffamily\bfseries\color{accent}}}
\makeatother
\newcommand{\nouppermark}{\rightmark}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\e}{\varepsilon}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\repo}{https://github.com/georgevenven/open-math-agents/tree/exact-subrank/exact-subrank}
\begin{document}
\thispagestyle{firstpage}
\noindent{\sffamily\bfseries\small\color{accent} ALGEBRAIC COMPLEXITY \quad / \quad RESEARCH NOTE}\par
\vspace{11pt}
\noindent{\sffamily\bfseries\color{ink}\fontsize{23}{26}\selectfont
A quadratic bound for the exact subrank\\of matrix multiplication\par}
\vspace{8pt}
\noindent{\sffamily\small George Vengrovski\quad\textperiodcentered\quad Submitting contributor\quad\textperiodcentered\quad AI-generated work}
\par\bigskip
\noindent\textbf{Abstract.}
How many independent scalar products can one recover exactly from a single
matrix product by linear encoding and readout? Over every field, a product
of shape \(b\times a\) by \(a\times c\) yields at most \((a+1)bc/(b+c)\)
such products. At square side \(r\) this gives \(r(r+1)/2\), with equality
precisely at \(r=1,3\). We obtain the bound by counting how many generic
columns and dual rows suffice to recover each input coordinate. At
equality the three matrix spaces admit simultaneous matrix-unit bases.
A regular tripartite graph then rules out all odd sides above three.
This gives \(Q_4=9\) over every field and separates exact and border
subrank over \(\C\) for every \(r\ge2\).

\section{The problem and the bounds}
For a field \(\F\) and positive integers \(a,b,c\), write \(Q(b,a,c)\) for
the largest \(n\) for which linear maps
\[
 X:\F^n\to\F^{b\times a},\qquad Y:\F^n\to\F^{a\times c},\qquad
 L:\F^{b\times c}\to\F^n
\]
satisfy \(L(X(x)Y(y))=(x_i y_i)_{i=1}^n\) for all \(x,y\). This is the
subrank of the matrix multiplication tensor under exact restriction.
The maps on the three factors are independent. Write \(Q_r=Q(r,r,r)\),
suppressing the field.

\begin{theorem}\label{th:bound}
For every field and all positive dimensions,
\[
 Q(b,a,c)\le \frac{(a+1)bc}{b+c}, \qquad
 Q_r\le \frac{r(r+1)}2 .
\]
The rectangular bound also holds after either cyclic permutation.
\end{theorem}

\begin{theorem}\label{th:sharp}
For positive \(r\), equality \(Q_r=r(r+1)/2\) holds if and only if
\(r\in\{1,3\}\). In particular,
\[
 (Q_1,Q_2,Q_3,Q_4)=(1,2,6,9),\qquad 12\le Q_5\le14 .
\]
\end{theorem}

\noindent Kopparty, Moshkovitz and Zuiddam~\cite[Section 9]{KMZ}
ask for the exact subrank. Our results give partial answers. The
general value remains open. Theorem~\ref{th:bound} also appeared in our
earlier note on triangle-free matrices~\cite[Section 8]{Tower}. We give
the proof here because its equality conditions drive Theorem~\ref{th:sharp}.

\newpage
\section{A dimension bound for measurements}\label{sec:measure}
For spaces \(A,B,C\) of dimensions \(b,a,c\), respectively, put
\(X_i=X(e_i)\in\Hom(B,A)\) and \(Y_j=Y(e_j)\in\Hom(C,B)\).
Every output functional on \(\Hom(C,A)\) has the form
\(M\mapsto\tr(MZ_\ell)\) for a unique \(Z_\ell:A\to C\), since opposite
matrix units are dual under the trace pairing. Thus the exact restriction
is equivalent to the identities
\begin{equation}\label{eq:diag}
 \tr(X_iY_jZ_\ell)=\id_{\{i=j=\ell\}}\qquad(1\le i,j,\ell\le n).
\end{equation}
Bilinearity gives the converse, and cyclic invariance explains the three
choices of middle dimension. Each family is linearly independent by
testing a putative relation against matching pairs in the other families.
For the upper bounds we may extend a witness to an infinite field such
as \(\F(T)\). Identity~\eqref{eq:diag} persists entry by entry. We need
no assertion about invariance of subrank under extension. We keep the
notation $\F$ for the resulting field.

\subsection{Simultaneous choice of a basis}
Choose a basis \(v_1,\ldots,v_a\) of \(B\) and its dual basis
\(w_1,\ldots,w_a\). In \((\F^n)^*\) let \(U_j\) be the span of the
\(b\) entries of \(X(x)v_j\) as linear forms in \(x\). Define \(V_j\)
using the \(c\) entries of \(w_jY(y)\) as forms in \(y\).
For \(I\subseteq[a]\) write \(U_I=\sum_{j\in I}U_j\), and likewise
for \(V_I\). Write \(\e_i\) for the \(i\)-th coordinate form.

We can require simultaneously that \(\dim U_I\) and the set of indices
\(i\) with \(\e_i\in U_I\) depend only on \(|I|\), and likewise for
\(V_I\). Indeed, for each subset take its measurement matrix, both alone
and augmented by each single coordinate row. For every such matrix choose
a minor attaining its maximum rank over invertible bases. The dual basis
introduces only powers of the determinant in denominators. The product of
the nonzero numerator polynomials and the basis determinant is nonzero
somewhere over an infinite field. There all ranks are maximal. Permuting
the basis shows that each maximum depends only on the subset size for
any fixed augmentation. Equality of the augmented and original ranks
tests membership.

\subsection{The first recovery times}
Let \(t_i\) be the least \(k\) for which \(\e_i\in U_I\) for a
\(k\)-element set \(I\). Every such set works. Define \(u_i\)
analogously for \(V_I\). Injectivity gives \(1\le t_i,u_i\le a\).

\begin{lemma}\label{lem:budget}
The first recovery times satisfy
\[
 \sum_i\frac1{t_i}\le b,\qquad
 \sum_i\frac1{u_i}\le c,\qquad t_i+u_i\le a+1\quad\text{for every }i.
\]
\end{lemma}

\begin{proof}
Put \(d_k=\dim U_I\) for \(|I|=k\), \(m_k=\#\{i:t_i\le k\}\).
The same \(m_k\) independent coordinate forms belong to every such
\(U_I\). For \(1\le k<a\), choose \(k+1\) positions and quotient by
the span of those common forms. Each \(k\)-subfamily now spans dimension
\(d_k-m_k\), and the whole family spans dimension \(d_{k+1}-m_k\).
Choose a basis of the whole span from the union of its subspaces.
Assign each basis vector one source position. Each vector survives in
at least \(k\) of the \(k\)-subfamilies. Hence
\[
 (k+1)(d_k-m_k)\ge k(d_{k+1}-m_k).
\]
\newpage
\noindent Rearranging and using \(m_a=d_a=n\) gives
\begin{align*}
 \sum_i\frac1{t_i}
 &=\frac{m_a}{a}+\sum_{k=1}^{a-1}\frac{m_k}{k(k+1)}\\
 &\le\frac{d_a}{a}+\sum_{k=1}^{a-1}
   \left(\frac{d_k}{k}-\frac{d_{k+1}}{k+1}\right)=d_1\le b .
\end{align*}
Interchanging the two families gives the second bound.

For the last assertion fix \(i\) and take \(|I|=t_i-1\).
The form \(\e_i\) lies outside \(U_I\), so there exists \(x\) with
\(x_i\ne0\) and \(X(x)v_j=0\) for \(j\in I\). Indeed the annihilator of
the common kernel is precisely the row span of the measurements.
If \(\e_i\notin V_{I^c}\), we can likewise choose \(y\) with \(y_i\ne0\)
and \(w_jY(y)=0\) for \(j\notin I\). Then
\[
 X(x)Y(y)=\sum_{j=1}^a (X(x)v_j)(w_jY(y))=0,
\]
contradicting \(x_i y_i\ne0\) after readout. Thus
\(u_i\le |I^c|=a+1-t_i\).
\end{proof}

\section{The bound and its equality conditions}
\begin{proof}[Proof of Theorem~\ref{th:bound}]
Assume \(n>0\). Cauchy--Schwarz and Lemma~\ref{lem:budget}, applied to
ordinary numbers regardless of field characteristic, give
\[
 n^2/b+n^2/c\ \le\ \sum_i(t_i+u_i)\ \le\ (a+1)n.
\]
Dividing yields the stated bounds.
\end{proof}

\para{Integer refinement}
For \(s=a+1\) and any integer \(0\le j\le a\), one also has
\begin{equation}\label{eq:refined}
 sn\le b j(j+1)+c(s-j)(s-j-1).
\end{equation}
Indeed, for \(t=t_i\), \(u=u_i\), the expression
\(j(j+1)/t+(s-j)(s-j-1)/u-s\) is at least its value at \(u=s-t\).
That value is \(s(t-j)(t-j-1)/(t(s-t))\), nonnegative by integrality.
Now sum and apply the lemma.

\para{Square equality}
For \(a=b=c=r\) the simpler estimate
\[
 2r\ \ge\ \sum_i(1/t_i+1/u_i)\ \ge\ 4n/(r+1)
\]
shows that equality requires \(t_i=u_i=(r+1)/2\) for every \(i\).
In particular the bound is strict for every positive even side.

Suppose henceforth that \(r=2k-1\) and \(n=rk\). Write
\(\XX,\YY,\ZZ\) for the three matrix spans. In a basis as in
Section~\ref{sec:measure}, any \(k\) columns of \(X\in\XX\) determine \(X\),
and any \(k\) dual rows of \(Y\in\YY\) determine \(Y\). The target spaces
have dimension \(rk=n\), so each of these evaluations is an isomorphism.
Cyclic rotation gives both row and column versions for each space.
Different rotations may use different generic bases.

\newpage
\section{Rigidity at an odd side}\label{sec:rigidity}

We continue under the equality assumption \(r=2k-1\), \(n=rk\).
All further arguments concern the three spaces over the extension field.

\begin{lemma}\label{lem:rankone}
Every \(X_i,Y_i,Z_i\) has rank one.
\end{lemma}
\begin{proof}
Fix the common basis for the columns of \(X\) and rows of \(Y\).
In \(\XX\), set the first \(k-1\) columns to zero, obtaining a space
\(\mathcal H\). Evaluation on column \(k\) maps \(\mathcal H\)
isomorphically onto \(A\) because the first \(k\) columns of a member
of \(\XX\) can be specified uniquely and arbitrarily.

Fix \(i\). For \(X=X(x)\in\mathcal H\) with \(x_i=0\), we have
\(\tr(Z_iXY)=0\) for all \(Y\in\YY\). Only the last
\(r-k+1=k\) rows of \(Y\) enter, and they are arbitrary.
Thus every one of the last \(k\) columns of \(Z_iX\) vanishes.
In particular \(Z_i\) kills column \(k\) of each such \(X\).
These columns span a space of dimension at least \(r-1\), because
\(x_i=0\) costs at most one dimension in \(\mathcal H\).
Consequently \(\rank Z_i\le1\), and the diagonal identity ensures
\(Z_i\ne0\). Rotate the argument for \(X_i\) and \(Y_i\).
\end{proof}

Write
\[
 X_i=a_i\beta_i,\qquad Y_i=b_i\gamma_i,\qquad Z_i=c_i\alpha_i
\]
with vectors \(a_i,b_i,c_i\) in \(A,B,C\) and covectors
\(\alpha_i,\beta_i,\gamma_i\) on \(A,B,C\), respectively. Then
\begin{equation}\label{eq:scalar}
 \beta_i(b_j)\gamma_j(c_\ell)\alpha_\ell(a_i)
   =\id_{\{i=j=\ell\}} .
\end{equation}

\subsection{Images of single rows and columns}
For every nonzero \(\alpha\in A^*\), \(\dim(\alpha\XX)\ge k\).
Indeed one can prescribe \(k\) columns and hence their \(k\) scalar
values under \(\alpha\). Dually, prescribing \(k\) rows gives
\(\dim(\XX b)\ge k\) for every nonzero \(b\in B\). These conclusions
apply to \emph{all} nonzero covectors and vectors, even though the
evaluation isomorphisms used generic bases. The cyclic versions hold
as well. In particular each list of vectors and covectors spans its
ambient space. For instance, a nonzero \(b\) annihilated by every
\(\beta_i\) would give \(\XX b=0\).

\begin{lemma}\label{lem:images}
Put \(K_i=\alpha_i\XX\subseteq B^*\) and \(T_i=\YY c_i\subseteq B\).
Then \(\dim K_i=\dim T_i=k\) and \(T_i^\perp\subset K_i\) has codimension
one, where \(\perp\) denotes the annihilator. The cyclic versions hold.
\end{lemma}
\begin{proof}
The natural pairing on \(K_i\times T_i\) pulls back under two surjections
to
\[
       (\alpha_i X(x))(Y(y)c_i)=x_i y_i.
\]
It therefore has rank one. Its left kernel \(K_i\cap T_i^\perp\)
has dimension \(\dim K_i-1\), at most \(r-\dim T_i\). Both dimensions
are at least \(k\), and \(r+1=2k\), so equality holds throughout.
\end{proof}

\newpage
\section{Simultaneous matrix-unit coordinates}\label{sec:coordinates}
Suppose \(k\ge2\). Choose a basis of \(A^*\) among the \(\alpha_i\),
a basis of \(B^*\) among the \(\beta_i\), and a basis of \(C^*\) among
the \(\gamma_i\). Use the corresponding dual bases on \(A,B,C\).
We will show that the three spaces are spans of matrix units in these
same coordinates. The individual generators need not be matrix units.

\begin{lemma}\label{lem:common}
If \(\alpha_i(a_j)\ne0\), then \(K_i=K_j\).
\end{lemma}
\begin{proof}
Let \(P\) index the chosen basis of \(A^*\).
In the chosen coordinates the rows of \(\XX\) vary independently in
their respective \(K_p\). In fact the linear map
\[
 \XX\longrightarrow\bigoplus_{p\in P} K_p,\qquad
 X\longmapsto(\alpha_p X)_{p\in P}
\]
is injective and both dimensions are \(rk\) by Lemma~\ref{lem:images}.
This applies also to the rows of \(\YY\) and \(\ZZ\).

Group the chosen rows of \(\XX\) by equality of the spaces \(K_p\).
Expanding \(\alpha_i\) in the chosen basis shows that \(K_i\) equals
the sum of those \(K_p\) whose coefficients are nonzero, by independence
of the rows. All these spaces have dimension \(k\), so each equals
\(K_i\). Thus \(\alpha_i\) is supported on a single group.

The coordinate \(x_\ell\) of \(X=X(x)\) has the formula
\[
 x_\ell=\tr(XY_\ell Z_\ell)
       =\gamma_\ell(c_\ell)\,\alpha_\ell X b_\ell .
\]
It depends only on the group of \(\alpha_\ell\). Project \(X_j\)
onto the rows in the group of \(\alpha_j\), setting other rows to
zero. This preserves membership in \(\XX\). Every coordinate \(x_\ell\)
is unchanged, since the coordinates belonging to the discarded groups
were already zero. Hence the projection fixes \(X_j=a_j\beta_j\),
so \(a_j\) is supported on the group of \(\alpha_j\).
If \(\alpha_i(a_j)\ne0\), the groups coincide.
\end{proof}

\begin{proposition}\label{prop:units}
Each of \(\XX,\YY,\ZZ\) is a coordinate subspace in the chosen bases.
\end{proposition}
\begin{proof}
By the row independence just proved for \(\YY\), each \(T_i=\YY c_i\)
is coordinate. Every row evaluated on \(c_i\) independently gives
either zero or an arbitrary scalar.

Now \(K_i\) is spanned by the \(\beta_j\) with \(\alpha_i(a_j)\ne0\).
Since \(\dim K_i=k\ge2\), choose such a \(j\ne i\).
For every \(Y\in\YY\), we have \(\alpha_i X_jYc_i=0\), so
\(\beta_j\) kills \(T_i\). But \(\beta_j(Y_jc_j)\ne0\) by
\eqref{eq:scalar}, hence \(T_j\ne T_i\).
By Lemmas~\ref{lem:images} and~\ref{lem:common},
\(T_i^\perp,T_j^\perp\) are distinct coordinate hyperplanes of the
same space \(K_i=K_j\). They span \(K_i\), making \(K_i\) coordinate.
Row independence now proves the claim for \(\XX\).
Rotate in the same bases for the other two spaces.
\end{proof}

\newpage
\section{The graph obstruction and small examples}\label{sec:graph}
Draw a tripartite graph whose parts are the chosen bases of \(A,B,C\),
with an edge for each allowed matrix unit in the three spaces. Every
row in each bipartite graph has degree \(k\) by Lemma~\ref{lem:images}.
Every column has degree at least \(k\) by the single-column estimate,
hence exactly \(k\) by the edge total \(rk\).

\begin{lemma}
Every edge belongs to precisely one triangle.
\end{lemma}
\begin{proof}
Two sets of \(k\) neighbors in the opposite part of size \(2k-1\) must
intersect. For an allowed entry \((p,q)\) of \(\XX\), choose \(X_i\)
with that entry nonzero. The bilinear form \(\tr(X_iYZ)\) on
\(\YY\times\ZZ\) has rank one by \eqref{eq:diag}. Restrict \(Y\)
to row \(q\) and \(Z\) to column \(p\). By Proposition~\ref{prop:units}
the surviving entries vary freely. The restricted form is
\[
   (X_i)_{pq}\sum_{s\ \mathrm{common}} Y_{qs}Z_{sp},
\]
of rank equal to the number of common neighbors. This gives the upper
bound one. Rotate for the other pairs.
\end{proof}

\para{Why \(k\ge3\) is impossible}
Fix a vertex in the third part with neighborhoods \(A_0,B_0\).
The graph between them is a perfect matching by triangle uniqueness.
Every vertex of \(A_0\) therefore meets all of \(B\setminus B_0\).
These latter vertices have full degree. Consequently the adjacency
matrix between the first two parts has block form
\[
 \begin{pmatrix} I_k & J_{k,k-1}\\ J_{k-1,k} & 0 \end{pmatrix},
 \qquad J_{s,t}\ \text{the all-ones matrix of size }s\times t .
\]
The \(k-1\) vertices outside \(A_0\) have the same neighborhood \(B_0\).
Those in \(A_0\) have mutually distinct neighborhoods different from
\(B_0\). For \(k\ge3\) there is just one class of repeated neighborhoods,
so every choice of the third vertex forces the same \(A_0\).
This leaves vertices outside \(A_0\) without neighbors in the third
part, a contradiction.

\para{Witnesses}
A triple \((p,q,s)\) specifies \(E_{pq},E_{qs},E_{sp}\) on the three
legs. For \(r=1,2\) take the \(r\) diagonal triples. For \(r\ge3\)
choose a derangement \(\pi\) of \(\{1,\ldots,r-1\}\) and take
\begin{equation}\label{eq:examples}
 (0,i,i),\quad(i,0,i),\quad(i,\pi(i),0)\qquad (1\le i<r).
\end{equation}
Each pair in fixed positions occurs at most once. A triangle formed
from the pairs has at most one zero. With one zero its other pair fixes
the triple. With no zeros the first and second symbols would both equal
the third, contradicting \(\pi(i)\ne i\). This gives \(3(r-1)\)
products. At sides three and four these are the six- and nine-cell
examples in Wanless~\cite[eq.~(4)]{W}, up to relabeling. Together with
strictness at even sides and at odd sides \(r\ge5\), these constructions
prove Theorem~\ref{th:sharp}.

\newpage
\section{Prior work and scope}

\para{Exact and border subrank}
Over \(\C\), Christandl, Lucia, Vrana and Werner~\cite[Proposition 15,
eq.~(29)]{CLVW} state the upper bound \(Q_r\le r^2-r\) for \(r\ge2\)
in the language of restricting the matrix multiplication state to a
GHZ state. This already gives \(Q_3\le6\). Their lower constructions
and those of Wanless~\cite{W} illustrate the connection with
progression-free sets. Our upper bounds are independent of these arguments.

Strassen's degeneration~\cite[Theorem 6.6]{S} and the geometric rank
calculation of Kopparty, Moshkovitz and Zuiddam~\cite[Theorem 6.1]{KMZ}
give border subrank \(\lceil3r^2/4\rceil\) over \(\C\). This permits
limits of restrictions. For \(r\ge3\), \(r(r+1)/2<3r^2/4\).
At \(r=2\), the strict even-side inequality gives \(Q_2=2<3\).
In particular, at side four the exact value is nine whereas the border
value is twelve. The separation at sides two and three follows already
from the earlier numerical bounds.

\para{The asymptotic gap}
For large \(r\), take a set \(S\subseteq[\,\lfloor r/4\rfloor\,]\)
without nonconstant three-term arithmetic progressions. Use triples
\((a,a+d,a+2d)\) with \(1\le a\le\lfloor r/2\rfloor\), \(d\in S\).
A triangle among their pair projections forces \(d_1+d_2=2d_3\),
hence all three differences agree and the labels coincide.
Behrend's construction~\cite{B} therefore gives
\(Q_r\ge r^2\exp(-O(\sqrt{\log r}))\) over every field.
The present bounds leave open whether \(Q_r=o(r^2)\) over \(\C\).
They concern extraction of scalar products and give no improved
algorithm for multiplying matrices.

\para{Formal verification and disclosure}
In the \href{\repo}{companion Lean 4 archive},
\texttt{ExactCapacity.lean} verifies Theorem~\ref{th:bound}.
The file \texttt{Sharpness.lean} verifies even strictness, the four
exact values and the lower bound at five.
Lean uses the entrywise pairing with the transpose of \(Z_\ell\).
The odd-side exclusion above three, \eqref{eq:refined}, and the
literature comparisons rely on the text. AI systems developed the
arguments, wrote the manuscript and formalizations, and reviewed them.
No separate human verification is reported.

\begingroup
\small
\setlength{\parskip}{0pt}

\endgroup
\end{document}